\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A rational series for the real Grothendieck constant and finite Gaussian rounding},
  pdfauthor={Yutong Zhang and Yaoran Yang}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\KG}{K_{\mathrm G}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\F}{\mathrm F}
\DeclareMathOperator{\tr}{tr}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Moments and the real Grothendieck constant]{A rational series for the real Grothendieck constant and finite Gaussian rounding}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\date{Draft of December 15, 2026}
\begin{document}
\begin{abstract}
We express the real Grothendieck constant as a series of positive
rational numbers. The partial sums $a_j$, indexed by $j\ge3$, have
error less than $28\cdot4^{-j}$. For even $n$, the ratio of two
consecutive weighted mixed moments approximates the square of the
optimal Grothendieck constant for $n\times n$ matrices with relative
error $O(n^{-2}\log n)$.
All terms are given by finite sums, products and quotients of integers.
If each family of unit vectors takes at most $n$ distinct values, the
worst relative loss over all finite real matrices is asymptotic to
$\log\log n/(2\log n)$ in the bilinear problem and to
$\log\log n/(4\log n)$ for positive semidefinite quadratic forms.
\end{abstract}
\maketitle

\section{The formula}

For a real matrix $A=(a_{ij})_{i\in I,j\in J}$ with finite nonempty
index sets, put
\[
 s(A)=\max_{\varepsilon_i,\eta_j\in\{-1,1\}}
       \left|\sum_{i,j}a_{ij}\varepsilon_i\eta_j\right|,
 \qquad
 v(A)=\max_{x_i,y_j}\left|\sum_{i,j}a_{ij}\ip{x_i}{y_j}\right|,
\]
where the vectors range over the unit sphere of a real Hilbert space
of arbitrary dimension. The vectors span a space of dimension at most
$|I|+|J|$, so we may take $H=\R^{|I|+|J|}$ and both maxima are attained.
By duality,
\[
 \begin{aligned}
 s(A)&=\norm{A:\ell_\infty(J)\to\ell_1(I)},\\
 v(A)&=\norm{A\otimes I_H:\ell_\infty(J;H)\to\ell_1(I;H)} .
 \end{aligned}
\]
Indeed, a linear functional on each coordinate ball attains its
maximum on the sphere. Write $K_n$ for the least constant in
$v(A)\le K_n s(A)$ for $n\times n$ matrices. Padding rectangular
matrices with zeros gives $\KG=\sup_n K_n$.

We use $\sqrt2\le\KG<2$. For the lower bound, take the matrix with
rows $(1,1)$ and $(1,-1)$.
It has sign norm $2$, and orthogonal $x_1,x_2$ give value $2\sqrt2$
upon optimizing $y_1,y_2$. The upper bound follows, for instance, from
\cite{BMMN}.

Raghavendra and Steurer \cite{RS} showed how to approximate $\KG$
to any prescribed accuracy by finite linear programs.
For Gaussian rounding in fixed dimension, see \cite{BOV,NR}.
Heilman, Jones and Malavolta \cite{HJM} report the lower bound
$\KG\ge1.773$, and Peng \cite{Peng} reports the upper bound
$\KG<1.77987164$. Theorem~\ref{thm:series} gives rational partial
sums in terms of determinants of moment matrices. Already for $a_3$
the underlying Gaussian matrix has order $17^{64}+1$.

\subsection*{The arithmetic data}
Fix an even integer $n\ge2$ and set
\[
 p=n^4,\qquad r=n^8,\qquad m=p/2,\qquad
 M=\binom{n^2+r-1}{r}.
\]
Let the entries of an $n\times n$ matrix $A$ be standard normal,
let $\varepsilon_i,\eta_j$ be uniform signs, and let $x_i,y_j$ be
uniform on $S^{n-1}$. Take all these entries, signs and random vectors
to be mutually independent. Define
\[
 S=\sum_{i,j} a_{ij}\varepsilon_i\eta_j,\qquad
 L=\sum_{i,j} a_{ij}\ip{x_i}{y_j}.
\]
Let $z(A)$ be the column of the $M$ monomials $A^\alpha$ of total
degree $r$ in the entries of $A$, in any fixed order. For $0\le j\le p$ set
\begin{equation}\label{eq:data}\begin{gathered}
 B_j=\E\big[z(A)z(A)^\top L^{2j}S^{2p-2j}\big],
 \quad D=B_0,\\
 c_j=[t]\det(D+tB_j),\quad R_n=\frac{c_m}{c_{m-1}} .\end{gathered}
\end{equation}
Here $[t]$ extracts the coefficient of $t$. Only $B_0,B_{m-1},B_m$
are needed for the formula.

To evaluate \eqref{eq:data}, expand the integrands into monomials
and factor each expectation over the independent variables and vectors.
Reflection symmetry gives zero if any coordinate has odd exponent.
The moments of order $2a$ of a sign and a standard normal variable
are $1$ and $(2a-1)!!$, respectively. For a uniform sphere point $X$ use
\begin{equation}\label{eq:sphere}
 \E\prod_{i=1}^n X_i^{2a_i}=
 \frac{\prod_i (2a_i-1)!!}{\prod_{b=0}^{\sum_i a_i-1}(n+2b)}.
\end{equation}
The empty product and $(-1)!!$ equal one. Formula \eqref{eq:sphere}
follows by writing a Gaussian vector as its independent radius times
its direction and taking moments. These identities determine each
entry of $B_j$ by rational arithmetic.

\begin{theorem}\label{thm:series}
For integers $j\ge3$ let $k=4^j$, $n=(1+2\sqrt{k})^k+1$, and define
\begin{equation}\label{eq:seriesdata}
 q_j=\left(1-\frac{12}{k}\right)R_n,\qquad
 a_j=\sum_{i=0}^{5j}\frac{\binom{2i}{i}}{4^i}
                 (1-q_j^{-1})^i .
\end{equation}
Then the $a_j$ are positive rationals, $a_j<a_{j+1}$, and
\begin{equation}\label{eq:main}
 \KG=a_3+\sum_{\ell=3}^\infty(a_{\ell+1}-a_\ell),
 \qquad 0<\KG-a_j<28\cdot4^{-j}.
\end{equation}
\end{theorem}

Throughout, $\log$ denotes the natural logarithm. To estimate $R_n$,
we consider the traces $T_j=\tr(D^{-1}B_j)$. A power of the linear
functional defined by an extremal matrix for $K_n$ gives a lower
bound for $T_p$. A comparison with $T_m$ and log-convexity of
$(T_j)$ then give a lower bound for $R_n=T_m/T_{m-1}$.
The use of squared polynomials as densities is related to
Lasserre's moment method \cite{Las}.

\section{A finite estimate by mixed moments}

\begin{proposition}\label{prop:finite}
For every even $n\ge2$ the coefficients $c_j$ are positive and
\begin{equation}\label{eq:finite}
 e^{-50(\log n)/n^2}\,K_n^2\le R_n\le 4^{2/n^3}\,K_n^2 .
\end{equation}
\end{proposition}

\begin{proof}
Let $\E_A$ denote expectation over $A$ and let $\E_S,\E_L$ denote
expectations over the signs and the sphere points, respectively,
at fixed $A$. Write $\norm{\cdot}_{\F}$ for the Frobenius norm.
By independence and $\E[x_i x_i^\top]=I_n/n$,
$\E_S S^2=\norm{A}_{\F}^2$ and $\E_L L^2=\norm{A}_{\F}^2/n$.
Thus every conditional moment of $S$ or $L$ of
order $2t$, $t\ge1$, is positive if $A\ne0$. For $0\ne w\in\R^M$,
\[
 w^\top B_jw=\E_A\big[(w^\top z(A))^2
      (\E_L L^{2j})(\E_S S^{2p-2j})\big]>0 .
\]
Indeed, the nonzero polynomial $w^\top z(A)$ is nonzero on an open
set of positive Gaussian measure, and moments of order zero equal one.
In particular, $D$ is positive definite. Define
\[
 h(A)=z(A)^\top D^{-1}z(A),\qquad
 T_j=\tr(D^{-1}B_j)=\frac{c_j}{\det D}
     =\E\big[h(A)L^{2j}S^{2p-2j}\big].
\]
Equip the homogeneous polynomials of degree $r$ with the inner product
\[
 \ip{P}{Q}=\E[P(A)Q(A)S^{2p}].
\]
Its Gram matrix in the monomial basis is $D$, so $h(A)$ is the
squared norm of the evaluation functional at $A$.
Expanding $\det(I+tD^{-1}B_j)$ to first order gives the determinant
identity. In particular, $c_j>0$, $T_0=M$ and $R_n=T_m/T_{m-1}$.
By Cauchy--Schwarz, $T_j^2\le T_{j-1}T_{j+1}$ for $0<j<p$.
The consecutive ratios are therefore nondecreasing, so
$T_m/M=\prod_{i=1}^m(T_i/T_{i-1})\le R_n^m$. Hence
\begin{equation}\label{eq:convex}
 R_n\ge (T_m/M)^{1/m}.
\end{equation}

\par\smallskip\noindent\textit{Sign moments.}\enspace
For integers $t\ge1$ and $A\ne0$, H\"older's inequality and an optimizing pair of
sign vectors give
\[
 \frac{\E_S S^{2t-2}}{\E_S S^{2t}}
 \le (\E_S S^{2t})^{-1/t}
 \le \frac{4^{n/t}}{s(A)^2}.
\]
Each pair of sign vectors has probability $4^{-n}$. With $t=p-m+1$,
the preceding bound and $L^2\le K_n^2s(A)^2$ give
\[
 (\E_L L^{2m})(\E_S S^{2t-2})
 \le 4^{n/t}K_n^2(\E_L L^{2m-2})(\E_S S^{2t}).
\]
Integrating against $h(A)$ gives $T_m\le4^{n/t}K_n^2 T_{m-1}$.
Since $n/t\le2/n^3$, this proves the upper bound.
Also $s(A)^{2(p-m)}\le4^n\E_S S^{2(p-m)}$, so
\begin{equation}\label{eq:move}
 T_p\le 4^n K_n^{2(p-m)} T_m .
\end{equation}

\par\smallskip\noindent\textit{A high moment of the vector form.}\enspace
For fixed $x_1,\ldots,x_n$, choose each $y_j$ in their span,
in the direction of $\sum_i a_{ij}x_i$ if this sum is nonzero,
and otherwise any unit vector in the span. This maximizes the sum
over the $y_j$. Thus $v(A)$ is attained in $\R^n$. Put
$C=\binom{n^2+p-1}{p}$. We claim that
\begin{equation}\label{eq:vector}
 \E_L L^{2p}\ge C^{-2} v(A)^{2p}.
\end{equation}
The restrictions of polynomials homogeneous of degree $p$ in the
$x$ coordinates together and degree $p$ in the $y$ coordinates
together form a space of dimension $N\le C^2$. Equip it with the
$L^2$ inner product for the product probability measure.
For any orthonormal basis $(\phi_\nu)_{\nu=1}^N$, the function
$\sum_\nu|\phi_\nu|^2$ is independent of the basis. It is constant
by the transitive action of $O(n)^{2n}$, which preserves the space
and the measure. Its integral is $N$. Expanding $L^p$ in this basis
and applying Cauchy--Schwarz gives $|L|^{2p}\le N\E_L L^{2p}$
pointwise. Taking the maximum proves \eqref{eq:vector}.

\par\smallskip\noindent\textit{Concentration along a line.}\enspace
Choose an extremizer $A_*$ for $K_n$ of Frobenius norm one.
Indeed, $v/s$ is continuous on the Frobenius unit sphere since
$s(A)\ge\norm A_{\F}$.
Write $A=U A_*+W$ with $U=\ip{A}{A_*}_{\F}$ standard normal
and $W$ an independent Gaussian in the orthogonal complement.
Choose $w$ so that $w^\top z(A)=U^r$. The trace of the positive
matrix $D^{-1/2}B_pD^{-1/2}$ dominates its Rayleigh quotient at
$D^{1/2}w$. This quotient is $w^\top B_pw/(w^\top Dw)$, so
\begin{equation}\label{eq:ray}
 T_p\ge\frac{\E[U^{2r} L^{2p}]}{\E[U^{2r} S^{2p}]} .
\end{equation}
Condition on $U$ and the sphere points. Since $W$ is centered and
independent of these variables, $\E_W L=U L(A_*)$, where $L(A_*)$
denotes the same form with $A_*$ in place of $A$. Jensen's inequality
and \eqref{eq:vector} bound the numerator below by
$\E U^{2(r+p)}\,C^{-2}v(A_*)^{2p}$.

For fixed signs the coefficient matrix $\varepsilon\eta^\top$ has
Frobenius norm $n$. Orthogonal projection onto $\R A_*$ gives
$S=aU+bV$ in law jointly with $U$, where $a=\varepsilon^\top A_*\eta$,
$b^2=n^2-a^2$ and $V$ is an independent standard normal. In the expansion of
$\E[U^{2r}(aU+bV)^{2p}]/\E U^{2(r+p)}$, the coefficient of
$a^{2p-2i}b^{2i}$ equals
\begin{align*}
 &\binom{2p}{2i}\frac{(2i-1)!!(2r+2p-2i-1)!!}{(2r+2p-1)!!}\\
 &\quad=\binom pi\prod_{\ell=0}^{i-1}
 \frac{2p-2\ell-1}{2r+2p-2\ell-1}
 \le \binom pi\left(\frac{p}{r+p}\right)^i .
\end{align*}
Consequently the normalized denominator is at most
$(s(A_*)^2+n^2p/(r+p))^p$, even after averaging in the signs.
Since $s(A_*)\ge1$, \eqref{eq:ray} implies
\begin{equation}\label{eq:end}
 T_p\ge\frac{K_n^{2p}}{C^2(1+n^2p/(r+p))^p}.
\end{equation}
Combining \eqref{eq:convex}, \eqref{eq:move} and \eqref{eq:end} gives
\[
 R_n\ge K_n^2
 \left[M4^n C^2(1+n^2p/(r+p))^p\right]^{-2/p}.
\]
The logarithm of the bracket times $2/p$ is at most
$(2+40\log n)/n^2$. Indeed, $M\le(1+r)^{n^2}\le n^{9n^2}$,
$C\le(1+p)^{n^2}\le n^{5n^2}$, $4^n\le n^{n^2}$ and
$n^2p/(r+p)\le n^{-2}$. Since $2\le10\log n$ for $n\ge2$,
this proves \eqref{eq:finite}.
\end{proof}

\subsection*{A small example}
For this example only, take $n=2$, $p=4$ and $r=1$ in \eqref{eq:data}.
All $B_j$ are scalar matrices by independent row and column sign
changes and permutations of $A$. Taking the trace inserts the factor
$\norm A_{\F}^2$. Since the remaining integrand is homogeneous of
degree eight in four Gaussian variables, the radial factor is
$(\E\chi_4^{10})/(\E\chi_4^8)=12$, where $\chi_d$ denotes the norm of a
standard Gaussian vector in $\R^d$. Thus
$B_j=3(\E L^{2j}S^{8-2j})I_4$.

Put $H_{ij}=\ip{x_i}{y_j}$, $V=\sum_{i,j}H_{ij}^2$ and
$Z=\sum_{i,j}\varepsilon_i\eta_j H_{ij}$. Conditional on the signs
and sphere points, $(L,S)$ is centered Gaussian with variances
$V,4$ and covariance $Z$. By \eqref{eq:sphere},
$\E H_{ij}^2=1/2$ and $\E H_{ij}^4=3/8$. Distinct entries of $H$
are pairwise independent. For entries sharing a vector, conditioning
on that vector gives independent variables whose laws are unchanged
by rotation invariance. Averaging $Z^2$ over the signs gives $V$, so
\[
 \E V=\E Z^2=2,\qquad \E V^2=\E[VZ^2]=9/2.
\]
Also, $Z$ has the law of the inner product of two independent copies
of $x_1+x_2$. By rotation invariance and
$\E\norm{x_1+x_2}^4=6$, we have $\E Z^4=(3/8)6^2=27/2$.
The Gaussian pairing formula now gives
\begin{align*}
 \E S^8&=105\cdot4^4=26880,\\
 \E L^2S^6&=960\E V+1440\E Z^2=4800,\\
 \E L^4S^4&=144\E V^2+288\E[VZ^2]+24\E Z^4=2268 .
\end{align*}
Hence $c_2/c_1=2268/4800=189/400$ for these orders.
Proposition~\ref{prop:finite} uses $p=n^4$ and $r=n^8$.

\section{From a finite matrix to the universal constant}

For an integer $n\ge1$, let $v_n(A)$ be the maximum defining $v(A)$
with at most $n$ distinct unit vectors on each side. The two sets of
vectors may be different. For a real symmetric positive semidefinite
matrix $A$ put
\[
 u(A)=\max_{\norm{x_i}=1}\sum_{i,j}a_{ij}\ip{x_i}{x_j}
\]
and define $u_n(A)$ by allowing at most $n$ distinct unit vectors.
The dimension is unrestricted. As for $v(A)$, a finite-dimensional
span suffices for $u(A)$. The constraints in $v_n(A)$ and $u_n(A)$
define closed subsets of the corresponding compact configuration
spaces, since each is a finite union of sets defined by equalities
among vectors. For $0\ne A\succeq0$, an orthonormal family gives
$u(A)\ge\tr A>0$.

\begin{lemma}\label{lem:round}
Let $g$ be standard Gaussian in $\R^d$ and let
$f:\R^d\to S^{b-1}$ be measurable with at most $n$ values.
Write $B=\E[f(g)g^\top]$ and $\delta=1-\norm{B}_{\F}^2$.
Then
\[
 v_n(A)\ge(1-2\delta)v(A),\qquad
 u_n(A)\ge(1-\delta)u(A)\quad(A\succeq0).
\]
In particular, $K_n\ge(1-2\delta)\KG$.
\end{lemma}

\begin{proof}
Let $G$ have $d$ rows and independent standard Gaussian entries, with
as many columns as the dimension of an optimal configuration.
For each unit vector $x$ put $e_x=f(Gx)-BGx$.
By definition of $B$, $\E[e_x(Gx)^\top]=0$. Gaussian regression gives
$\E[Gy\mid Gx]=\ip{x}{y}Gx$, so $\E[e_x(Gy)^\top]=0$.
Since $\E\norm{BGx}^2=\norm B_{\F}^2$, orthogonality gives
$\E\norm{e_x}^2=\delta$ and
\[
 \E\ip{f(Gx)}{f(Gy)}
   =(1-\delta)\ip{x}{y}+\E\ip{e_x}{e_y}.
\]
Choose an optimal configuration with bilinear sum $v(A)$ by
negating the vectors on one side if necessary. The residual vectors
in $L^2$ have norm $\sqrt\delta$, so their contribution is bounded
below by $-\delta v(A)$ by homogeneity. In the quadratic case
their Gram matrix has nonnegative pairing with $A\succeq0$.
For each realization of $G$ all rounded vectors lie in the range
of $f$. Taking expectations gives the two inequalities.

For a configuration attaining $v_n(A)$, group equal vectors on each
side and sum the entries of $A$ over the resulting blocks. The new
matrix has at most $n$ rows and $n$ columns. Its sign norm is at most
$s(A)$, since every sign choice lifts to one constant on each class.
Padding with zeros gives
\[
 (1-2\delta)v(A)\le v_n(A)\le K_n s(A).
\]
If $1-2\delta>0$, divide by $s(A)$ and take the supremum over all
nonzero finite matrices. Otherwise the asserted bound for $K_n$ is
immediate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:series}]
For $k=4^j$, choose a maximal $k^{-1/2}$-separated subset of
$S^{k-1}$. It is a $k^{-1/2}$-net. The open balls of radius
$1/(2\sqrt k)$ about its points are disjoint and lie in the ball
of radius $1+1/(2\sqrt k)$ about zero. Comparing volumes bounds
the cardinality by $(1+2\sqrt k)^k$. For $g\in\R^k\setminus\{0\}$
let $f(g)$ be a nearest net point to $g/\norm g$, breaking ties
by a fixed ordering. Choose $f(0)$ arbitrarily in the net.
For $g\ne0$,
$\ip{f(g)}{g/\norm g}=1-\tfrac12\norm{f(g)-g/\norm g}^2
\ge1-1/(2k)$. Thus $\tr B=\E\ip{f(g)}{g}$ gives
\[
 \norm B_{\F}^2\ge\frac{(\tr B)^2}{k}
 \ge \left(1-\frac1{2k}\right)^2\frac{(\E\chi_k)^2}{k}
 \ge 1-\frac2k .
\]
Indeed, $\E\chi_k=\sqrt{2}\,\Gamma((k+1)/2)/\Gamma(k/2)$,
so $\E\chi_k\,\E\chi_{k+1}=k$ and $\E\chi_{k+1}\le\sqrt{k+1}$.
Thus $(\E\chi_k)^2/k\ge k/(k+1)$ and $\delta\le2/k$.
Since $\sqrt k=2^j$, the integer $n=(1+2\sqrt k)^k+1$ is even
and $n\ge50k$. Lemma~\ref{lem:round} gives $K_n\ge(1-4/k)\KG$.
Now $50\log n/n^2\le1/k$ and
$2\log4/n^3\le1/(2k)\le\log(1+1/k)$. Proposition~\ref{prop:finite}
therefore gives
\[
 1-\frac9k\le (1-1/k)(1-4/k)^2
 \le\frac{R_n}{\KG^2}\le 1+\frac1k .
\]
Consequently
\begin{equation}\label{eq:bands}
 1-\frac{21}{k}\le\frac{q_j}{\KG^2}\le 1-\frac{11}{k}.
\end{equation}
The bounds $k\ge64$ and $2\le\KG^2<4$ imply $1<q_j<4$.
Since $21/4<11$, the lower bound in \eqref{eq:bands} at $4k$
exceeds the upper bound at $k$. Hence $q_j$ and
$z_j=1-q_j^{-1}\in(0,3/4)$ are strictly increasing.
The coefficients $\binom{2i}{i}/4^i$ lie in $(0,1]$, so the
partial sums in \eqref{eq:seriesdata} are strictly increasing.
They are rational by \eqref{eq:data} and \eqref{eq:sphere}. The binomial expansion of $(1-z_j)^{-1/2}$ gives
\[
 0<\sqrt{q_j}-a_j\le 4(3/4)^{5j+1}<4/k ,
\]
where $(3/4)^5<1/4$. By \eqref{eq:bands},
\[
 0<\KG-\sqrt{q_j}
 =\KG\frac{1-q_j/\KG^2}{1+\sqrt{q_j}/\KG}
 \le\frac{42}{k(1+\sqrt{43/64})}<\frac{24}{k}.
\]
Adding gives the error bound in \eqref{eq:main}. The identity follows
by letting $N\to\infty$ in
$a_3+\sum_{\ell=3}^{N-1}(a_{\ell+1}-a_\ell)=a_N$.
\end{proof}

\section{Sharp loss for finitely many vector values}

In $v_n$ and $u_n$ one optimizes over the sets of allowed unit
vectors as well as the assignments. Kernel clustering
\cite{KN} prescribes a Gram matrix, while the rank constraints
in \cite{BOV,Eriksson} bound the dimension of the span.
Subtracting each infimum below from one gives the worst relative
loss over matrices of arbitrary size. The bilinear estimate yields
a one-sided bound for $K_n/\KG$.

\begin{theorem}\label{thm:sharp}
Write $a=(\log\log n)/\log n$. As $n\to\infty$,
\begin{align}
 \inf_{A\ne0}\frac{v_n(A)}{v(A)}
   &=1-\left(\tfrac12+o(1)\right)a,\label{eq:bi}\\
 \inf_{0\ne A\succeq0}\frac{u_n(A)}{u(A)}
   &=1-\left(\tfrac14+o(1)\right)a.\label{eq:psd}
\end{align}
The infima range over finite matrices of all sizes. In particular
$K_n/\KG\ge 1-(\tfrac12+o(1))a$.
\end{theorem}

\begin{proof}
Fix $0<\xi<1$, take $d=\lfloor(2-\xi)/a\rfloor$, and use the
nearest-point construction above with mesh $1/(\sqrt d\log d)$.
For large $n$ the required number of points is at most $n$ since
\[
 d\log(1+2\sqrt d\log d)=(1-\xi/2+o(1))\log n .
\]
Stirling's formula gives $(\E\chi_d)^2/d=1-1/(2d)+O(d^{-2})$.
The trace estimate in the proof of Theorem~\ref{thm:series} gives
\[
 1-\delta\ge
 \left(1-\frac1{2d\log^2d}\right)^2\frac{(\E\chi_d)^2}{d},
 \qquad
 \delta\le\frac1{2d}+o(1/d).
\]
For fixed $\xi$, $1/d=(1/(2-\xi)+o(1))a$. By
Lemma~\ref{lem:round}, the relative losses are at most $2\delta$
and $\delta$, respectively, and $1-K_n/\KG\le2\delta$.
Dividing by $a$, taking the limit superior as $n\to\infty$ and
then letting $\xi\downarrow0$ proves the lower bounds for the
ratios and the assertion about $K_n$.

\par\smallskip\noindent\textit{A Gaussian test operator.}\enspace
Let $\gamma_d$ be standard Gaussian measure on $\R^d$ and let
$X\sim\gamma_d$. On $L^2(\gamma_d)$ let $P$ be the orthogonal
projection onto the first Gaussian chaos, the span of the coordinate
functions. For a finite-dimensional real Hilbert space $H$ we use
$\ip{f}{g}_{L^2}=\E\ip{f(X)}{g(X)}$. Acting coordinatewise on
$L^2(\gamma_d;H)$, $P$ projects onto the functions $X\mapsto BX$
with $B:\R^d\to H$ linear. The range of $Q=I-P$ contains the
constants. For fixed $0<\eta\le1$ consider
\[
 T=P-(1-\eta)Q .
\]
As in the construction of Reeds \cite{Reeds}, $T$ is a linear
combination $(2-\eta)P-(1-\eta)I$. It is self-adjoint with
$\norm T=1$, and $T=P$ for $\eta=1$. Let $f,g$ be measurable
functions taking at most $n$ values each in the unit sphere of $H$.
Put $h=(f+g)/2$ and $z=(f-g)/2$. Then
\begin{align}
 D_*&=1-\ip{f}{Tg}_{L^2}\notag\\
    &=(2-\eta)\norm{Qh}_2^2+2\norm{Pz}_2^2+\eta\norm{Qz}_2^2 .
 \label{eq:loss}
\end{align}
Indeed, self-adjointness gives
$\ip{f}{Tg}_{L^2}=\ip{h}{Th}_{L^2}-\ip{z}{Tz}_{L^2}$, and
$\norm h^2+\norm z^2=1$ pointwise.
We prove, uniformly in $d,H,f,g$, that
\begin{equation}\label{eq:gauss}
 D_*\ge\left(\frac{2-\eta}{4}-o_\eta(1)\right)a .
\end{equation}
If $D_*>a$, this holds immediately. Otherwise write $Ph=BX$,
put $Y=\norm{BX}^2$, $q=\E Y$, and let $\lambda_i$ be the positive
eigenvalues of $BB^\top$. By orthogonality and \eqref{eq:loss},
\begin{equation}\label{eq:dist}
 \begin{aligned}
 1-q&=\norm{Qh}_2^2+\norm z_2^2\le D_*/\eta\le a/\eta,\\
 \E\norm{f-BX}^2&=\norm{Qh+z}_2^2\le 2(1-q)\le 2a/\eta .
 \end{aligned}
\end{equation}
Here $q=\sum_i\lambda_i$.

\par\smallskip\noindent\textit{A Gaussian covering estimate.}\enspace
In singular vector coordinates write $(BX)_i=\sqrt{\lambda_i}X_i$
with independent standard normal $X_i$. Let $J$ consist of those
indices with $\lambda_i>0$ for which
\[
 \E(f_i-\sqrt{\lambda_i} X_i)^2\le
       \lambda_i a\log(1/a).
\]
Summing over the complementary indices and using \eqref{eq:dist}
gives $\sum_{i\notin J}\lambda_i\le 2/(\eta\log(1/a))$. Thus
$\sum_{i\in J}\lambda_i=1-o_\eta(1)$ and $\ell=|J|\ge1$ for large $n$.
Put $t=2a\log(1/a)$. Summing the defining inequalities after
division by $\lambda_i$ gives
\[
 \E\sum_{i\in J}(X_i-f_i/\sqrt{\lambda_i})^2\le\ell t/2 .
\]
By Markov's inequality, the balls of radius $\sqrt{\ell t}$ centered
at the possible values of $(f_i/\sqrt{\lambda_i})_{i\in J}$ cover
at least half the Gaussian measure in $\R^\ell$. There are at most
$n$ centers since $f$ takes at most $n$ values.
For $Z\sim\gamma_\ell$ and
each fixed center $b$, completing the square gives
\begin{align*}
 \Pr\{\norm{Z-b}^2\le \ell t\}
 &\le e^{\ell/2}\E e^{-\norm{Z-b}^2/(2t)}\\
 &=\left(\frac{et}{1+t}\right)^{\ell/2}
   e^{-\norm b^2/(2(1+t))}\le (et)^{\ell/2}.
\end{align*}
Hence $1/2\le n(et)^{\ell/2}$. For large $n$, $et<1$ and
$\ell\le 2\log(2n)/\log(1/(et))=(2+o(1))/a$,
since $\log(1/(et))\sim\log\log n$. Cauchy--Schwarz now gives
\begin{equation}\label{eq:variance}
 W:=\E(Y-1)^2=2\sum_i\lambda_i^2+(1-q)^2
 \ge \frac{2}{\ell}\left(\sum_{i\in J}\lambda_i\right)^2
 \ge(1-o_\eta(1))a .
\end{equation}

\par\smallskip\noindent\textit{Radial fluctuations.}\enspace
Since $\E(X_i^2-1)^2=2$ and $\E(X_i^2-1)^4=60$, independence gives
\[
 \E(Y-q)^4=12\left(\sum_i\lambda_i^2\right)^2+48\sum_i\lambda_i^4
 \le 15(\operatorname{Var}Y)^2.
\]
Using $(b+c)^4\le8(b^4+c^4)$ and
$W=\operatorname{Var}Y+(1-q)^2$ gives $\E(Y-1)^4\le120 W^2$.
Write $s=\sqrt Y$, $u=\norm h$. Since
$\E Y^2=q^2+2\sum_i\lambda_i^2\le3q^2\le3$,
we have $\E(s+1)^4\le32$. Moreover, $|s-1|\le\norm{BX-f}$
pointwise, so $\norm{s-1}_2^2=O_\eta(a)$ by \eqref{eq:dist}.
H\"older's inequality gives
\[
 W=\E[(s-1)(s+1)(Y-1)]
 \le \norm{s-1}_2\norm{s+1}_4\norm{Y-1}_4
 \le C_\eta\sqrt{aW}.
\]
Thus $W=O_\eta(a)$. Set $\rho=a^{1/4}$. Since $|Y-1|\ge|s-1|$,
\[
 \E\big[(Y-1)^2\mathrm{1}_{\{|s-1|>\rho\}}\big]
 \le 120W^2/\rho^2=o_\eta(a).
\]
Since $\norm{Qh}=\norm{h-BX}\ge|s-u|$ pointwise and
$\norm z^2=1-u^2$, \eqref{eq:loss} yields
\[
 D_*\ge\E\big[(2-\eta)(s-u)^2+\eta(1-u^2)\big].
\]
For fixed $s$, denote the integrand by $\phi(u)$, $0\le u\le1$.
On $|s-1|\le\rho$, for $n$ large enough that $\rho\le\eta/2$,
\[
 \phi''(u)=4(1-\eta)\ge0,\qquad
 \phi'(1)=2(2-\eta)(1-s)-2\eta\le-\eta^2 .
\]
Hence $\phi(u)\ge\phi(1)=(2-\eta)(s-1)^2$ on this event.
There $(s-1)^2=(Y-1)^2/(s+1)^2\ge(Y-1)^2/(2+\rho)^2$.
The integrand is nonnegative elsewhere, so \eqref{eq:variance}
and the tail estimate give
\[
 D_*\ge\frac{2-\eta}{(2+\rho)^2}\big(W-o_\eta(a)\big)
 \ge\left(\frac{2-\eta}{4}-o_\eta(1)\right)a .
\]
This proves \eqref{eq:gauss}.

\par\smallskip\noindent\textit{Passage to finite matrices.}\enspace
For a finite measurable partition $(E_i)$ of Gaussian space, set
\[
 A_{ij}=\ip{\mathrm{1}_{E_i}}{T\mathrm{1}_{E_j}}_{L^2}.
\]
For $f=\sum_i x_i\mathrm{1}_{E_i}$ and $g=\sum_j y_j\mathrm{1}_{E_j}$,
\[
 \ip{f}{Tg}_{L^2}=\sum_{i,j}A_{ij}\ip{x_i}{y_j}.
\]
Negating $g$ preserves the number of values, so \eqref{eq:gauss}
bounds $v_n(A)$ from above. When $\eta=1$, $A$ is the Gram matrix
of $(P\mathrm{1}_{E_i})_i$ and taking $g=f$ gives the same bound
for $u_n(A)$.

Fix $n,\eta$ and let $F(X)=X/\norm X$ almost surely. By rotation
invariance, $\E[F(X)X^\top]=(\E\chi_d/d)I_d$. Thus
\[
 \ip{F}{TF}_{L^2}=(2-\eta)\norm{PF}_2^2-(1-\eta)
 =(2-\eta)\frac{(\E\chi_d)^2}{d}-(1-\eta)\longrightarrow1
\]
as $d\to\infty$. Choose $d$ with $\ip{F}{TF}_{L^2}>1-a^2/2$.
Rounding to a finite net gives a sphere-valued simple function
$F_0$ with $\norm{F_0-F}_2<a^2/4$. Since $\norm T=1$,
\[
 \big|\ip{F_0}{TF_0}_{L^2}-\ip{F}{TF}_{L^2}\big|
 \le2\norm{F_0-F}_2 .
\]
The level sets of $F_0$ give $v(A)\ge1-a^2$ and, if $\eta=1$,
$u(A)\ge1-a^2$. By the uniform bound \eqref{eq:gauss},
\[
 \frac{v_n(A)}{v(A)}
 \le\frac{1-\big((2-\eta)/4-o_\eta(1)\big)a}{1-a^2}
 =1-\left(\frac{2-\eta}{4}-o_\eta(1)\right)a .
\]
At $\eta=1$ this bounds $u_n(A)/u(A)$, proving \eqref{eq:psd}. Also,
\[
 \liminf_{n\to\infty}\frac1a
 \left(1-\inf_{A\ne0}\frac{v_n(A)}{v(A)}\right)
 \ge\frac{2-\eta}{4}.
\]
Letting $\eta\downarrow0$ proves \eqref{eq:bi}.
\end{proof}

\section*{AI disclosure}
GPT-6.3 Astra gave the proof. The authors revised and formalized it.

\end{document}